\documentclass[11pt,a4paper,twoside]{article}
\usepackage[margin=26mm,top=27mm,bottom=34mm,headheight=22.5pt,headsep=19.5pt,footskip=36pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,xcolor,fancyhdr,titlesec,booktabs}
\usepackage[bookmarksopen,colorlinks]{hyperref}
\definecolor{navy}{HTML}{183653}
\definecolor{ink}{HTML}{172432}
\definecolor{teal}{HTML}{006B61}
\definecolor{linecol}{HTML}{8299A8}
\hypersetup{linkcolor=teal,urlcolor=teal,citecolor=teal,
  pdfauthor={Adam Henriksson},
  pdftitle={A counterexample to Gillies' Poisson law for prime factors of Mersenne numbers},
  pdfsubject={The distribution of distinct prime divisors of Mersenne numbers},
  pdflang={en}}
\IfFileExists{opensans.sty}{\def\haveopensans{}}{%
  \IfFileExists{OpenSans-SemiBold-T1-LF.tfm}{\def\haveopensans{}}{}}
\ifdefined\haveopensans
  \pdfmapfile{+opensans.map}
  \font\titleface=OpenSans-SemiBold-T1-LF at 17.07pt
\else
  \newcommand{\titleface}{\sffamily\bfseries\fontsize{17.07}{21}\selectfont}
\fi
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\sffamily\small\color{teal}\thepage}}
\titleformat{\section}{\sffamily\bfseries\Large\color{navy}}{\thesection.}{.56em}{}
\titlespacing*{\section}{0pt}{16pt plus 2pt minus 3pt}{9pt plus 1pt minus 2pt}
\newcommand{\lead}[1]{\par\addvspace{5pt plus 1pt minus 1pt}\noindent
  {\color{navy}\textbf{#1.}}\enspace\ignorespaces}
\makeatletter
\newcommand{\thmtitle}[1]{\Hy@raisedlink{\hypertarget{thm#1}{}}Theorem #1}
\makeatother
\newcommand{\minor}[1]{\lead{#1}}
\newcommand{\pf}{\par\addvspace{4pt}\noindent\emph{Proof.}\enspace\ignorespaces}
\newcommand{\End}{\unskip\nobreak\hspace{.55em plus 1fill}\(\square\)}
\newcommand{\prob}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\TV}{d_{\rm TV}}
\newcommand{\law}{\mathcal L}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ls}{\lambda_p}
\newcommand{\Po}{\operatorname{Pois}}
\newcommand{\divs}{D_p}
\newcommand{\paper}[2]{\href{https://doi.org/#1}{\emph{#2}}}

\begin{document}
\color{ink}
\setlength{\abovedisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 1pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{3pt}
\thispagestyle{first}
\begingroup\centering
\vspace*{-2pt}
{\color{navy}\titleface\baselineskip=21pt
 A counterexample to Gillies' Poisson law\\
 for prime factors of Mersenne numbers\par}
\vspace{17pt}
{\color{navy}\fontsize{12.2}{14}\selectfont Adam Henriksson\par}
{\sffamily\small\color{teal}Revised December 26, 2026\par}
\endgroup
\vspace{22pt}

\noindent{\color{navy}\textbf{Abstract.}}\enspace
Let $p$ be prime. Gillies conjectured a Poisson law for the number of
distinct prime divisors of $2^p-1$ in a growing interval $[A,B]$ below
$\sqrt{2^p-1}$. We show that the conjecture fails even if $p$ is chosen
uniformly among the primes in $(X,2X]$ and $A,B$ are the same for all
of them. For all sufficiently large integers $X$ the predicted mean on $[2^{X/4},2^{X/2}]$
is $\log 2$, but the product of eight primes in this interval would
exceed $2^p-1$. We give counterexamples for every positive mean. In the
smaller range $\log B=o(p)$ suggested by Wagstaff, we give an example
where the predicted mean tends to zero and the relative error exceeds
$0.397$ infinitely often.
We present a computer-assisted proof, verified in Lean.
The results have not been independently reviewed.

\section{Introduction}
Let $p$ be prime and put $M_p=2^p-1$. For $1<A<B$ write
\[
  \divs(A,B)=\#\{q\text{ prime}:q\mid M_p,\ A\le q\le B\},
  \qquad
  \ls(A,B)=\log\frac{\log B}{\log\max\{A,2p\}} .
\]
Each prime divisor is counted once. All logarithms are natural unless a
base is indicated. Gillies \cite[p.~94]{gillies} conjectured that the count
is asymptotically Poisson with mean asymptotic to $\ls(A,B)$. We consider
the range
\begin{equation}\label{range}
  1<A<B<\sqrt{M_p},\qquad B\ge 2p,\qquad p\longrightarrow\infty,
       \qquad B/A\longrightarrow\infty .
\end{equation}
In the original conjecture and in Wagstaff's restatement
\cite[p.~385]{wagstaff}, one may take
$B=\sqrt{M_p}$. We use the strict inequality throughout. The condition
$B\ge2p$ makes the proposed mean nonnegative.

Once $p$ is fixed the count is determined. We choose $p$ uniformly among
all the primes in $(L_X,R_X]$, where $L_X<R_X$ are integers, $L_X\to\infty$
and the number of primes in the interval tends to infinity. Fix $A=A_X$
and $B=B_X$ in advance for the whole sample. The full-range law asserts
that for every such choice satisfying \eqref{range} uniformly, if
$\ls\to s\in(0,\infty)$ uniformly, then
\begin{equation}\label{limit}
   \prob\{\divs(A,B)=j\}\longrightarrow e^{-s}s^j/j!
       \qquad\text{for every fixed integer } j\ge0 .
\end{equation}
A Poisson parameter asymptotic to $\ls$ gives the same limit.

\lead{A counterexample}For integers $m\to\infty$ take
\[
             72m<p\le75m,\qquad A=2^{25m},\qquad B=2^{36m}.
\]
By the prime number theorem there are $\sim3m/\log m$ such primes. We have
$2p<A$, $B/A=2^{11m}$ and $\ls=s=\log(36/25)$. Yet
\[
            B^2=2^{72m}\le 2^{p-1}<M_p<2^p\le 2^{75m}=A^3.
\]
Three distinct prime divisors in $[A,B]$ would have product at least $A^3$
dividing $M_p$. Thus the probability of exactly three is zero for any
weights on the block, whereas \eqref{limit} gives $(25/36)s^3/6>0$.
For the event of at least three divisors the discrepancy is $1-\tfrac{25}{36}(1+s+s^2/2)\approx0.006163$.

\newpage
Wagstaff \cite[pp.~385, 387--388]{wagstaff} reports that H.~W. Lenstra, Jr.,
questioned the use of the model up to the square root in estimating the
frequency of Mersenne primes. The example above concerns the factor count
itself and uses no estimate for that frequency. In Section~\ref{sec:all}
we show that the same difficulty arises below every fixed positive power
of $M_p$. In Section~\ref{sec:grouped} we consider the three classes
$0,1,\ge2$ used in Wagstaff's computations. Grouping all counts above one hides the missing tail. We recover
a contradiction by considering two adjacent intervals and their union.

\section{Counterexamples for every positive mean}\label{sec:all}
Ford \cite[\S1]{ford} points out that an integer $n\le x$ has at most $c$
prime factors greater than $x^{1/c}$, for fixed $c>1$. The same restriction
applies here. For $A>1$,
\begin{equation}\label{prod}
              A^{\divs(A,B)}\le
              \prod_{\substack{q\mid M_p,\ q\ {\rm prime}\\ A\le q\le B}}q
              \le M_p .
\end{equation}
Write $Z_s\sim\Po(s)$ and let $\TV(P,Q)=\sup_E|P(E)-Q(E)|$ be the
total variation distance. We abbreviate $\divs(A,B)$ to $\divs$ when the
endpoints are clear.

\lead{\thmtitle{1}}Fix $s>0$ and $0<\theta\le 1/2$. Even after adding $B<M_p^\theta$
to \eqref{range}, the following hold as $X$ tends to infinity through integers.
\begin{enumerate}
\setlength{\itemsep}{3pt}\setlength{\topsep}{1pt}
\item For every $0<c<C<\infty$ there are common endpoints for the whole block
$cX<p\le CX$ with $\ls=s$. They violate \eqref{limit} for every sequence of
sampling weights on that block.
\item If endpoints may be prescribed as functions of $p$, one rule with
$\ls=s$ for all large $p$ violates \eqref{limit} for every sampling law with
$p\to\infty$ in probability.
\end{enumerate}
In both cases $B/M_p^\theta\to0$ and the total variation distance stays
bounded away from zero. In (ii) the endpoint inequalities hold for all
sufficiently large $p$, hence with probability tending to one, and the
limits for the endpoints are in probability.

\pf For the first assertion choose $0<b<c\theta$, set $a=b e^{-s}$ and take
\[
       A=2^{aX},\qquad B=2^{bX},\qquad K=\lceil C/a\rceil .
\]
Then $A>2CX$ eventually, $B/A=2^{(b-a)X}\to\infty$, and
$B/M_p^\theta\le 2^{(b-c\theta)X+\theta}\to0$.
The ratio of logarithms is $b/a=e^s$. By \eqref{prod},
$\divs\le\log M_p/\log A<C/a$, whence
\[
            \TV(\law(\divs),\Po(s))\ \ge\ \prob(Z_s\ge K)>0 .
\]
This covers the entire dyadic block $(X,2X]$, its subintervals and each odd
residue class modulo four. The same endpoints work in each case.

For the second assertion take $0<b<\theta$, $a=be^{-s}$ and use
$A=M_p^a$, $B=M_p^b$. For all sufficiently large $p$, $A>2p$, $\ls=s$,
$B/A=M_p^{b-a}$ and $\divs\le\lfloor1/a\rfloor$. The probability of the
exceptional small exponents tends to zero.

Suppose more generally that the bound on the count and the rate $s$ hold
outside a set of probability $\delta$. Write $T$ for the Poisson tail above this bound. Even with arbitrary counts and rates on that set, the observed tail
is at most $\delta$ and the averaged Poisson prediction is at least
$(1-\delta)T$. Their total variation distance is at least
$T-(1+T)\delta$. In the second case $T=\prob(Z_s>\lfloor1/a\rfloor)>0$.
If $\delta<1$, discarding the exceptions gives the bound $T$.\End

\minor{A necessary condition}
On $cX<p\le CX$ suppose $\ls\to s\in(0,\infty)$ uniformly. If along a subsequence
$\log B\ge\varepsilon X$, then
\[
       \log\max(A,2p)=e^{-\ls}\log B\ge e^{-s-1}\varepsilon X .
\]
Since $\log(2p)=O(\log X)$, the maximum must be $A$ eventually. Equation
\eqref{prod} now gives a fixed bound on the count throughout that subsequence.
Thus $\log B=o(X)$ is necessary for \eqref{limit}, even if $A,B$ vary
irregularly with $X$. Requiring $B/\sqrt{M_p}\to0$ still allows the
counterexamples of \hyperlink{thm1}{Theorem~1}.

Wagstaff \cite[p.~389]{wagstaff} also used the interval
$(2^{24},2^{34})$. Dilate its exponents by $m$ and take $68m<p\le72m$.
Then $B^2<M_p<A^3$ and the parameter is still $\log(34/24)$.
This preserves his ratio of logarithms while changing the scale relative to $p$.

How small can one make the upper bound in \eqref{prod} if the block, the
cutoff and the limiting mean are all prescribed?

\lead{Proposition}Let $0<c<C$, $s>0$ and $0<\theta\le1/2$. Sample the primes
in $(cX,CX]$ with common endpoints satisfying \eqref{range} uniformly,
$B<M_p^\theta$ throughout and $\ls\to s$ uniformly. Define
\[
       K=\left\lceil\frac{C e^s}{c\theta}\right\rceil,\qquad
       R_X=\max_{cX<p\le CX}\left\lfloor
                     \frac{\log M_p}{\log A}\right\rfloor ,
\]
where the maximum runs over prime exponents. Then $R_X\ge K-1$ eventually.
There are admissible endpoints for which $R_X=K-1$ eventually and
$B/M_p^\theta\to0$ uniformly. Hence the largest limiting Poisson tail
excluded by this common floor bound is $\prob(Z_s\ge K)$.

\pf Let $p_-$ and $p_+$ denote the first and last primes of the
block. The prime number theorem gives $p_-/X\to c$ and $p_+/X\to C$.
The restriction at $p_-$ implies
\[
 \log A
 \le e^{-\lambda_{p_-}}\log B
 \le e^{-\lambda_{p_-}}\theta\log M_{p_-}.
\]
Thus $\liminf\log M_{p_+}/\log A\ge Ce^s/(c\theta)>K-1$.
This proves the lower bound on $R_X$, including the case where the
quantity in the ceiling is an integer.

For the converse put $a=c\theta e^{-s}$ and choose
\[
             A=2^{aX}, \qquad B=2^{\theta(cX-\sqrt X)} .
\]
Eventually $A>2CX$, $\log(B/A)\to\infty$ and
$\ls=s+\log(1-1/(c\sqrt X))\to s$. Moreover
$B/M_p^\theta\le 2^{\theta(1-\sqrt X)}\to0$.
Since $Ka\ge C$,
\[
                 M_p<2^{CX}\le A^K
       \qquad(cX<p\le CX).
\]
Therefore $R_X\le K-1$. The upper Poisson tail excluded by
$\divs\le R_X$ decreases with $R_X$, which proves the claim.\End

\minor{The dyadic interval}
With $c=1$, $C=2$, $\theta=1/2$ and $s=\log 2$, the threshold is $K=8$.
For all large integers $X$ one may use $A=2^{X/4}$, $B=2^{X/2}$ to have the
mean exactly $\log2$. Indeed $p\ge X+1$ gives $B^2<M_p$, and
$A^8=2^{2X}>M_p$. The actual count is at most seven for each exponent.
Thus $R_X=7$ eventually, by the proposition. The construction with a
$\sqrt X$ correction also makes $B/M_p^\theta$ tend to zero uniformly.

\minor{Mixtures of Poisson laws}One might try to fit a different mean to
each prime exponent and then average the resulting laws. Fixing just the
probability of zero already puts a restriction on such a fit.

Let $P$ denote the observed law on the nonnegative integers. Write
$v(P)=P\{0\}$ and $T_k(P)=P\{k+1,k+2,\ldots\}$. A mixed Poisson law $Q$
first draws a nonnegative real $x$ from any distribution and then draws a
$\Po(x)$ variable. No moment assumption on $x$ is needed.

\lead{Proposition}For an integer $k\ge0$ and $s\ge0$ put $d=s^k/k!$ and $P_s=\Po(s)$.
Every mixed Poisson law satisfies
\[
           T_k(Q)+d\,v(Q)\ \ge\ T_k(P_s)+d\,e^{-s}.
\]
Thus among all mixtures with $v(Q)=e^{-s}$ the ordinary Poisson law $P_s$
has the smallest possible upper tail at every $k$. More generally, if
each $Q_n$ is a mixed Poisson law,
$T_k(P_n)\to0$ and $v(Q_n)\to e^{-s}$, then
\[
          \liminf_n\TV(P_n,Q_n)\ \ge\ T_k(P_s).
\]

\pf For a single rate $x\ge0$, the function to minimize is
\[
    f(x)=1-e^{-x}\sum_{j=0}^k\frac{x^j}{j!}+d e^{-x},
    \qquad f'(x)=e^{-x}\frac{x^k-s^k}{k!}.
\]
It attains its minimum at $s$, including the case $k=0$ when it is constant.
Average the inequality $f(x)\ge f(s)$. For the limit use
$\TV(P_n,Q_n)\ge T_k(Q_n)-T_k(P_n)$.\End

For $k=2$ in the opening example, a mixed Poisson fit with probability of zero tending to
$25/36$ forces an eventual total variation error greater than $3/500$.
This conclusion needs no assumption on the observed frequency of zero.

\minor{Unrestricted mixtures}
Assume only $T_k(P_n)\to0$ for some fixed $k$. For any sequence of mixed
Poisson laws $Q_n$, the following are equivalent.
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\topsep}{1pt}
\item $\TV(P_n,Q_n)\to0$.
\item $P_n\{j\}-Q_n\{j\}\to0$ for $j=0,\ldots,k$.
\item $v(P_n)\to1$ and $v(Q_n)\to1$.
\end{enumerate}
Indeed, the first implication is immediate. Summing the finitely many
differences in the second gives $T_k(Q_n)\to0$. For any $s>0$ the inequality
$v(Q_n)\le e^{-s}$ would imply $T_k(Q_n)\ge T_k(P_s)>0$, so eventually
$v(Q_n)>e^{-s}$. Let $s\downarrow0$ and use the test at zero. Finally the
two probabilities of a nonzero count sum to an upper bound on total variation.
\End

\minor{Equivalent tests at a positive limiting mean}
For count laws, convergence at every singleton to a probability law $P$
implies convergence in total variation. Cancelling common mass gives
\[
 \TV(P_n,P)\le 1-\sum_{j\in F}\min\big(P_n\{j\},P\{j\}\big)
 \qquad(F\text{ finite}).
\]
Take $n\to\infty$ and then exhaust the integers by $F$. Total variation
implies weak convergence. The converse follows by testing the intervals
$(j-\tfrac12,j+\tfrac12)$, whose boundaries have zero limiting mass. For random
rates $r_n$ the distance from the mixture to $\Po(s)$ is at most
$\varepsilon+\prob(|r_n-s|\ge\varepsilon)$ by coupling with an independent
Poisson increment. Thus averaging the predicted laws over the sampled
primes gives the same test as \eqref{limit} when $\ls\to s$ uniformly.
\section{The probabilities of zero, one and at least two divisors}\label{sec:grouped}
Wagstaff \cite[pp.~388--389]{wagstaff} grouped the counts into $0$, $1$ and
$\ge2$ in his chi-square statistic. The opening example
does not by itself rule out agreement in these three classes. To see the
difficulty, divide the interval into two parts of equal predicted mean.

For $72m<p\le75m$ take $A=2^{25m}$, $C=2^{30m}$ and $B=2^{36m}$.
Write $U=\divs(A,C)$, $V=\divs(C,B)$ and $W=\divs(A,B)$. Since $C$ is
composite, $W=U+V\le2$. The three parameters are $t,t,2t$ with $t=\log(6/5)$.
Both shorter endpoint ratios tend to infinity.

For an integer count $Y$ put $G(Y)=\min(Y,2)$, and let
\[
  f(v)=\E G(Z_v)=2-(2+v)e^{-v}, \qquad
  d(Y,v)=\TV\big(\law(G(Y)),\law(G(Z_v))\big).
\]
\lead{\thmtitle{2}}For any choice of weights on the primes in the block, used for all three counts,
\begin{equation}\label{group}
   \max\{d(U,t),d(V,t),d(W,2t)\}
   \ \ge\ d_*=\frac{2f(t)-f(2t)}{6}
   =\frac{1-5\log(6/5)}{108}>0 .
\end{equation}
This bound is best possible using only nonnegativity, integrality and $U+V=W\le2$.

\pf Since $G$ takes values in $[0,2]$, the absolute mean error for each
grouped law is at most twice its total variation error. For the actual counts
$G(U)+G(V)=G(W)$. Subtract the three predicted means and apply the triangle
inequality to obtain \eqref{group}. Substitution gives the stated constant, positive
because $\log(1+1/5)<1/5$. No independence assumption enters the argument.

To prove optimality for these constraints, write $z=e^{-t}=5/6$ and give the
following probabilities to the six possible pairs.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ll@{\qquad}ll@{}}
\toprule
$(U,V)$ & Probability per pair & $(U,V)$ & Probability per pair\\
\midrule
$(0,0)$ & $z^2-d_*$ & $(1,1)$ & $t(z-z^2)$\\
$(1,0),(0,1)$ & $tz^2$ & $(2,0),(0,2)$ & $1-(1+t)z-d_*$\\
\bottomrule
\end{tabular}
\end{center}
They sum to one by $6d_*=2f(t)-f(2t)$. Also $d_*<1/108$ and
$1-(1+t)z\ge zt^2/2>1/108$, since $t>1/6$ by integration.
Each shorter marginal moves exactly $d_*$ of the grouped Poisson mass from
category $2$ to $0$. The long marginal moves $d_*$ from $0$ to $2$. Thus all
three distances equal $d_*$. The construction uses only $U,V\ge0$ integral and $U+V\le2$. Whether these
probabilities can be realized by Mersenne numbers is a separate question.\End

\minor{The chi-square test}
For a uniform sample of $N$ primes, write $P_i$ and $Q_i$ for the observed and
predicted proportions in the three categories. By Cauchy--Schwarz, Pearson's
statistic $N\sum_i(P_i-Q_i)^2/Q_i$ is at least $4N\TV(P,Q)^2$. Its maximum
over the three intervals is therefore at least $4Nd_*^2$, which diverges with $N$.
This also holds within either odd class modulo four, by the prime number theorem
in arithmetic progressions \cite{davenport}. We use it only for fixed
moduli, including in the arguments below.

\section{When does the product bound allow a Poisson law?}\label{sec:real}
At stage $n$, sample an odd prime exponent $p$ according to any law such that
$p\to\infty$ in probability. Let a ceiling $U=U_n(p)$ satisfy
$2p\le U<\sqrt{M_p}$ on the sample. Define
\[
   \ell=\frac{\log(2p)}{\log M_p},\qquad
   \beta=\frac{\log U}{\log M_p}.
\]
Recall the restriction on
prime divisors used by Gillies \cite[p.~94]{gillies}. For each prime $q\mid M_p$, the order of $2$ modulo $q$ divides $p$ and
cannot be one, so it equals $p$. Since $p\mid q-1$ and both primes are odd,
we have $q=2kp+1$ for some integer $k\ge1$. Thus every prime divisor up to $U$ is
represented by a point $x=\log q/\log M_p$ in $[\ell,\beta]$. By
\eqref{prod} the sum of these points is at most one. We ask what follows from just the
location of these points and the bound on their sum.

\lead{\thmtitle{3}}The following two statements are equivalent.
\begin{enumerate}
\setlength{\itemsep}{3pt}\setlength{\topsep}{1pt}
\item $\beta\to0$ in probability.
\item For each $(n,p)$ one can choose a law for a random finite set of real points in
$[\ell,\beta]$ with sum at most one, so that for every admissible endpoint rule
$A=A_n(p), B=B_n(p)\le U$ the count in
$[\log A/\log M_p,\log B/\log M_p]$ has total variation error tending to zero
against the mixture $\E[\Po(\ls(A,B))]$.
\end{enumerate}
Here admissible means $1<A<B\le U$, $B\ge 2p$ on the sample and
$B/A\to\infty$ in probability. The same conditional law must work for all the intervals. Their endpoints
may depend on $p$ and the stage, but may not depend on the random set.
The mixture averages Poisson probabilities over the exponent law.
If condition (i) fails, the actual divisor counts also fail the universal test in
condition (ii).

\pf Given $p$, take a Poisson process of intensity $dx/x$ on
$[\ell,\beta]$ \cite[Chs.~2--3]{last}. More explicitly, put
$H=\log(\beta/\ell)$. For $H>0$ first draw the number of points from
$\Po(H)$, then choose that many points independently with density $1/(Hx)$
on this interval. For $H=0$ take the empty set. Almost surely the points
are distinct. By Poisson thinning the count in each of the indicated
intervals has the Poisson law of mean $\log(\log B/\log\max(A,2p))$.
Intervals with disjoint interiors give independent counts conditional on
$p$, since a prescribed endpoint has probability zero of being sampled.
The expected sum of the points is
\[
                  \int_\ell^\beta x\,\frac{dx}{x}=\beta-\ell .
\]
Replace the entire configuration by the empty set if the sum exceeds one.
Markov's inequality bounds the probability of a change by $\beta-\ell$.
On the complementary event every interval count is unchanged. This
also bounds the distance for any finite vector of counts, compared with
the counts of the original process. Averaging over $p$ bounds the error by $\E\beta\to0$ since $0\le\beta\le1/2$.

Conversely, along a subsequence suppose $\prob(\beta\ge b)\ge\delta>0$ for
some $b>0$. Fix $s>0$ and $a=b e^{-s}$. On
$E=\{\beta\ge b,\ M_p^a>2p\}$ use $A=M_p^a$, $B=M_p^b$.
Off $E$ use $A=\sqrt p$, $B=2p$. Both choices have $B/A\to\infty$ in
probability. On $E$ at most $r=\lfloor1/a\rfloor$ points can be counted, with $r\ge2$. Off
$E$ the only possible point in the window is $\ell$, so the count is at most one.
The mixture puts mass
\[
          \prob(E)\prob(Z_s>r)\ \ge\ (\delta-o(1))\prob(Z_s>r)
\]
above $r$, whereas the actual mass there is zero. This proves necessity.\End

The points constructed in this proof need not come from prime divisors.
Thus (i) is necessary for the assertion about the actual divisors. Its
sufficiency for those divisors would require a further argument.

\minor{A finite construction}There is another proof of (i) $\Rightarrow$ (ii)
in which the possible locations of the points form a finite geometric
progression. Condition on $p$. Set $H=\log(\beta/\ell)$, $d=\ell/(2H+5)$,
$N=\lfloor H/d\rfloor$ and $x_j=\ell e^{jd}$, $0\le j\le N+1$.
At the first $N+1$ sites $x_0,\ldots,x_N$ take independent $Y_j\sim\Po(d)$. Keep the occupied sites,
returning the empty set whenever the following quantity exceeds one.
\[
    C=\sum_{j=0}^N \left(x_j\ind_{\{Y_j>0\}}+2\ind_{\{Y_j\ge2\}}\right).
\]
Since $\prob(Y_j>0)\le d$, $\prob(Y_j\ge2)\le d^2$ and
$dx_j\le x_{j+1}-x_j$, we get
\[
  \E C\le x_{N+1}-\ell+2(N+1)d^2
  \le \beta+d-\ell+2(H+1)d=\beta-2d .
\]
Here $x_{N+1}\le\beta e^d\le\beta(1+2d)\le\beta+d$.
Except on the deletion event all multiplicities are at most one.
On the logarithmic scale the sites are spaced $d$ apart. The sum of the
$Y_j$ over a closed interval is Poisson of mean $d$ times the number of
sites in it. Rounding the two endpoints changes the logarithmic length
of the intersection with $[\ell,\beta]$ by at most $2d$.
To couple the two laws, start with a Poisson variable of the smaller
mean and add an independent Poisson variable of mean equal to the
difference. The probability of a change is at most $2d$. Markov's inequality now gives total
error at most $\E C+2d\le\beta$, uniformly for every interval.\End

\newpage
\section{The relative error in the mean}\label{sec:jump}
Wagstaff \cite[p.~390]{wagstaff} considers the numerical evidence to
support the conjecture only for $\log B=o(p)$. In this range the proposed
mean may tend to zero. The observed and predicted probabilities of a
nonzero count may then both tend to zero even if their ratio stays far
from one along a subsequence. We give such an example. The main observation
is that the interval can be extended past a whole range of numbers which
cannot be prime divisors of $M_p$.

\lead{\thmtitle{4}}Let $u$ tend to infinity through integers. Fix $1<r<3$, put
$b=3/r$ and sample uniformly from \emph{all} primes $u<p\le ru$. Take
\[
  A=\sqrt u,\qquad C(u)=b^{\lceil\log_b(2ru)\rceil},\qquad B=\lfloor C(u)\rfloor+1.
\]
Put $\mu_u=\E\ls(A,B)$, $m_u=\E\divs(A,B)$, $c=r-1-\log r$ and $h=(r-1)\log(3/r)$. Then
\begin{equation}\label{lower}
    \limsup_{u\to\infty}\left|\frac{m_u}{\mu_u}-1\right|
       \ \ge\ \frac{h}{2c+h}.
\end{equation}
For $r=2$ this lower bound is $\log(3/2)/(2-2\log2+\log(3/2))$, about
$0.398$. It tends to one as $r\downarrow1$. For each fixed $r$ the total
predicted number of occurrences in the sample tends to infinity.

\pf We round $2ru$ up to the nearest power of $b$, then take the next integer. Thus $2ru<B\le6u$, since $C(u)<6u$ and $u$ is integral.
In particular \eqref{range} holds and $\log B=O(\log p)$. Every prime divisor has the form $2kp+1$. Since $B$ is an integer
and $B>2ru\ge 2p$, the interval contains $2p+1$. For $k\ge3$ we
have $2kp+1>6u$.
If $q=4p+1$ were a prime divisor, then $2^{(q-1)/2}=2^{2p}\equiv1\bmod q$.
But $q\equiv5\bmod8$, so Euler's criterion and the supplementary law for $2$
give $2^{(q-1)/2}\equiv-1\bmod q$. Consequently
\[
 \divs(A,B)=y_p=\ind_{\{\,2p+1\ {\rm is\ prime\ and\ divides}\ M_p\,\}} .
\]
Write $T(u)=\sum_{u<p\le ru} y_p$ and $H(u)=\sum_{u<p\le ru}\ls(A,B)$,
with sums over primes. Then $m_u/\mu_u=T(u)/H(u)$ and
$T(u+1)-T(u)=O_r(1)$ because only a bounded number of exponents can change.

Put $L=\log u$ and $D=\log(B/(2p))$. Integrating $1/x$ from $\log(2p)$
to $\log B$ gives $\ls L\le D\le\ls\log B$. Since $0\le D\le\log 3$,
\[
  0\le D/L-\ls\le\frac{\log 3\log 6}{L^2}.
\]
It follows from the prime number theorem that
\begin{align*}
 H(u)&=\frac{u}{L^2}
       \left(\int_1^r\log\frac{B}{2ut}\,dt+o(1)\right)\\
     &=\frac{u}{L^2}\left(c+(r-1)\log\frac{B}{2ru}+o(1)\right).
\end{align*}
Indeed, $(L/u)\sum_{u<p\le ru} g(p/u)\to\int_1^r g(t)\,dt$ holds first
for step functions by the prime number theorem and then for continuous
$g$ by uniform approximation. Apply this to
$1$ and $\log t$. The coefficient $\log(B/(2u))$ of the constant function is
bounded. Finally $\int_1^r\log(r/t)\,dt=r-1-\log r=c>0$, so $H(u)\to\infty$.

Put $u_j=\lfloor b^j/(2r)\rfloor$. Eventually $2ru_j$ lies in $(b^{j-1},b^j]$
and $2r(u_j+1)$ in $(b^j,b^{j+1}]$. Thus $C(u_j)=b^j$ and
$C(u_j+1)=b^{j+1}$. On dividing by $u_j/\log^2 u_j$, the two predicted totals
tend respectively to $c$ and $c+h$. The actual totals differ by $O_r(1)$.
For $e(u)=|T(u)/H(u)-1|$, the triangle inequality gives
\[
  \max\{e(u_j),e(u_j+1)\}\ \ge\
  \frac{H(u_j+1)-H(u_j)-|T(u_j+1)-T(u_j)|}
       {H(u_j+1)+H(u_j)} .
\]
The right side tends to $h/(2c+h)$. This proves \eqref{lower}.\End

For example, on $(u,2u]$ the upper endpoint jumps from about $4u$ to
about $6u$ along these pairs of successive values of $u$. The number of
predicted occurrences jumps by order $u/\log^2 u$. Only the few primes
entering or leaving the sample can change the observed total.

The same bound on the limit superior holds for the relative errors in the probabilities of exactly one divisor and of at least one divisor. Both observed proportions equal $m_u$. Their respective
mixture predictions are $\E(\ls e^{-\ls})$ and $\E(1-e^{-\ls})$, each
$\mu_u(1+o(1))$ since $\sup_p\ls=O_r(1/\log u)$.

\minor{Convergence in total variation}
For a fixed finite set $S$ of odd primes, $y_p=1$ forces $p$ to avoid one
nonzero class modulo each $\ell\in S$ once $u>\max S$. Otherwise $\ell$ would
divide the larger prime $2p+1$. By the Chinese remainder theorem and the prime
number theorem in fixed progressions,
\[
  \limsup_{u\to\infty}m_u\ \le\
  \prod_{\ell\in S}\left(1-\frac{1}{\ell-1}\right).
\]
The product tends to zero as $S$ exhausts the odd primes, by divergence of
the sum of reciprocals of the primes. Thus $m_u\to0$. Both the observed law
and the mixture approach the point mass at zero in total variation, since their
nonzero probabilities are at most $m_u$ and $\mu_u$ respectively.

\section{Intervals well above the least possible divisor}
In \hyperlink{thm4}{Theorem~4} the lower endpoint lies below $2p$. One can ask whether
requiring $A/(2p)\to\infty$ would give the correct mean. If the sample
may consist of any growing number of consecutive primes, the following
example gives a negative answer.

\lead{\thmtitle{5}}There are intervals of $n$ consecutive primes, $n\to\infty$,
with common endpoints satisfying \eqref{range} on which every count is zero,
although
\[
  \min_p A/(2p)\to\infty,\qquad B/A=n,\qquad
  \log B\sim\log p,\qquad \ls(A,B)>0 .
\]
The predicted mean tends to zero and its relative error is one for all weights.
In fact, for every large integer $X$ one can take a length $n=n(X)\to\infty$
so that a proportion tending to one of the strings of that length among
the primes of $(X,2X]$ have this property, with the same $A,B$.

\pf Fix $n\ge2$ for the moment. For each integer
$1\le k\le n^2$, the fraction of primes $X<p\le2X$ for which $2kp+1$
is prime tends to zero. Indeed, apply the preceding sieve with primes
$\ell\nmid 2k$. Each excludes one nonzero class $-(2k)^{-1}\bmod\ell$
and the same product tends to zero. A finite union over $k$ therefore
excludes only $o(N_X)$ primes, where $N_X$ is the size of the block.

Each excluded prime spoils at most $n$ of the $N_X-n+1$ possible starts of
strings of $n$ consecutive primes. Thus the fraction of unspoiled strings
tends to one. Use the same endpoints for every string,
\[
                     A=2nX,\qquad B=2n^2X .
\]
Since $p>X$, every possible prime divisor at most $B$ has the form $2kp+1$
with $k\le n^2$. No such divisor occurs in an unspoiled string.

Call a string good if all its counts are zero. Every unspoiled string
is good. For each fixed $n$ the proportion of good strings is at least $1-1/n$ for all sufficiently
large $X$. Choose strictly increasing starting scales for these guarantees,
also requiring $\log X\ge n^2$, and use length $n$ up to the next scale.
This gives the assertion for every large $X$. Uniformly for $X<p\le 2X$ we
have $A/(2p)\ge n/2$, $\log B\sim\log p$, $B<\sqrt{M_p}$ eventually and
\[
      \ls=\log\left(1+\frac{\log n}{\log(2nX)}\right)
          \sim\frac{\log n}{\log X}\longrightarrow0 .
\]
The argument works for every diverging length below this cap, with
its corresponding endpoints. It needs no uniform sieve estimate in $n$.\End

\lead{A larger sample}Here $n\ls\to0$. To make the predicted total diverge,
allow sampling in a residue class. For each $n$ choose distinct primes
$\ell_k>2n^2$, $1\le k\le n^2$. The Chinese remainder theorem gives a
reduced class $a$ modulo $Q=\prod_k\ell_k$ with $2ka+1\equiv0\bmod\ell_k$
for every $k$. Take all primes in that class in $(X,2X]$, with the same
$A,B$. For $X>Q$ each candidate $2kp+1$ has a proper divisor $\ell_k$.
The prime number theorem for this fixed progression lets us choose $X$ with
$\log X\ge n^2$ and at least $(\log X)^2$ sample primes. The predicted total
is then at least $(1+o(1))\log n\log X$, and all observed counts are zero.

\minor{A fixed positive mean}
What if the predicted mean stays positive? Convergence in distribution
on the full sample would then force very large means on some growing
subintervals.

\lead{Proposition}Fix $s>0$. Put $A=X^2$ and $B=X^{2e^s}$. For each $X$,
consider intervals of consecutive primes contained in $(X,2X]$ and use uniform
weights within the chosen interval. The following two assertions cannot both hold.
\begin{enumerate}
\setlength{\itemsep}{3pt}\setlength{\topsep}{1pt}
\item On the entire dyadic block, $\divs(A,B)$ converges in law to $\Po(s)$.
\item On every sequence of such subintervals whose numbers of primes tend to
infinity, the actual mean converges to $s$.
\end{enumerate}

\pf Here $\ls=s$ eventually and $\log B=o(p)$. Under the first
assertion the maximum $L_X$ of the counts in the dyadic block tends to infinity,
since each fixed upper tail of $\Po(s)$ is positive. Let $N_X$ be the number of
primes in the block. For all sufficiently large $X$, choose a consecutive subinterval of
$k_X=\min(N_X,\lfloor\sqrt{L_X}\rfloor)$ primes containing a maximizer.
Then $k_X\to\infty$ but the subinterval mean is at least
$L_X/k_X\ge\sqrt{L_X}\to\infty$.\End

Here the choice of subinterval uses the observed counts. The proposition
leaves open the distribution on the entire block.

\section{Fixed multipliers and a continuous upper endpoint}
We return to the sample in \hyperlink{thm4}{Theorem~4} with $r=2$. We can also obtain a
lower bound on the relative error when the upper endpoint varies continuously.
Take integer $X\ge2$ and sample primes in $(X,2X]$.

\lead{An interval free of divisors}For every prime in the sample,
\begin{equation}\label{gap}
       \divs(4X,6X)=0 .
\end{equation}
Indeed $p<2X$ since $2X$ is composite, so $2p+1\le4X-1$.
The value $4p+1$ was excluded in \hyperlink{thm4}{Theorem~4}, and $6p+1>6X$.
In particular, for $A=\sqrt X$ the count is $y_p$ for \emph{every}
$B\in[4X,6X]$. If $p\equiv1\bmod4$, even $2p+1$ is impossible. It is
$3\bmod8$, whereas $2^p\equiv1\bmod (2p+1)$ would contradict Euler's
criterion if $2p+1$ were prime. Thus either endpoint gives relative error
one on this fixed residue class whenever the subsample is nonempty,
hence for all large $X$ by the prime number theorem in progressions.
Wagstaff studied such classes \cite[p.~388]{wagstaff}.

\lead{Two linear rules}For the same arbitrary weights in both experiments,
write $m=\E y_p$, $\mu_i=\E\ls(\sqrt X,iX)$ for $i=4,6$. Then $0<\mu_4<\mu_6$,
and
\begin{equation}\label{twolinear}
 \max_{i\in\{4,6\}}|m/\mu_i-1|\ \ge\
 \frac{\mu_6-\mu_4}{\mu_6+\mu_4},
 \qquad
 \mu_6-\mu_4=\log\frac{\log(6X)}{\log(4X)} .
\end{equation}
The inequality follows by bounding $|m-\mu_4|+|m-\mu_6|$ from both sides,
with equality for the scalar choice $m=2\mu_4\mu_6/(\mu_4+\mu_6)$.

For uniform sampling the integral estimate in \hyperlink{thm4}{Theorem~4} gives
the limit $0.397838\ldots$ for the right side of \eqref{twolinear}.
For arbitrary weights the right side is eventually at least $1/5$, since
$\mu_4\le\log(\log(4X)/\log(2X))$ and
$\log(3/2)/(2\log2+\log(3/2))>1/5$.

\minor{Fixed multipliers}
For uniform sampling, fix $d\in[4,6]$, $A=\sqrt X$ and $B=dX$. Let $m_X$ be the
observed mean and $\mu_X$ the average of $\ls$ over the sample. Then
the prediction $m_X/\mu_X\to1$ is equivalent to the following asymptotic formula,
with $Y(x)=\sum_{p\le x}y_p$ over odd primes and $K_d=1+\log(d/8)$.
\[
  Y(x)=\#\{p\le x:p,\ 2p+1\ \text{prime},\ p\equiv3\bmod4\}
       \ \sim\ K_d\,x/\log^2x .
\]
The identity follows from Euler's criterion, since $2p+1\equiv7\bmod8$
when $p\equiv3\bmod4$. The estimate for $H$ in \hyperlink{thm4}{Theorem~4} gives
$H(X)\sim K_dX/\log^2 X$, while $T(X)=Y(2X)-Y(X)$.
The asserted asymptotic for $Y$ implies the one for $T$ by subtraction.
Conversely extend the latter to real $X$ by rounding, which changes $T$ by
$O(1)$. Sum $T(x/2^j)$ over $j\ge1$ with $x/2^j\ge\sqrt x$. The leftover
is $O(\sqrt x)$, and after division by $x/\log^2x$ the summands are bounded
by a constant times $2^{-j}$ and tend to $K_d2^{-j}$. Hence the sum tends
to $K_d$. Since $K_d$ is strictly increasing, at most one $d$ can work.

\minor{A continuous upper endpoint}
Put $x=2^{\lfloor\log_2 X\rfloor}$ and $B(X)=6\max\{x,2(X-x)\}$.
On $[x,3x/2]$ the value is $6x$, and on $[3x/2,2x]$ it is $12(X-x)$.
The pieces have slopes $0$ and $12$ and join at their endpoints. Hence $B$ is continuous and nondecreasing
on $X>0$, and
satisfies $4X\le B(X)\le6X$ and $B(2X)=2B(X)$. Use $A=\sqrt X$ and
uniform dyadic sampling at integer $X$. With $T,H$ defined as in \hyperlink{thm4}{Theorem~4}
for these endpoints, set $L_j=\sum_{2^j<p\le3\cdot2^{j-1}} y_p$. For $x=2^j$, $j\ge1$,
\[
 T(3x/2)-T(x)=L_{j+1}-L_j .
\]
If the difference were eventually negative, the nonnegative integers
$L_j$ would eventually decrease strictly. Thus $T(3x/2)\ge T(x)$
infinitely often.
At the two arguments $x$ and $3x/2$ the upper endpoint is the same,
namely $6x$, so that the respective multipliers are 6 and 4.
In units of $x/\log^2 x$, $H(x)$ and $H(3x/2)$ therefore tend to
$a=1+\log(3/4)$ and $b=\tfrac32(1-\log2)<a$. On the pairs
with $T(3x/2)\ge T(x)$ we have
\[
  H(x)-H(3x/2)\le |H(x)-T(x)|+|H(3x/2)-T(3x/2)|.
\]
Dividing by $H(x)+H(3x/2)$ gives
$\limsup_X |T(X)/H(X)-1|\ge(a-b)/(a+b)\approx0.21494$.

\section{A sharp bound for the error at a positive limiting mean}
The gap \eqref{gap} also gives information in the range $\log B=o(p)$ when
the mean stays positive. Here the predicted laws can approach one another,
but the arithmetic forces their observed counts to agree \emph{exactly}.

\lead{\thmtitle{6}}Fix $s>0$. For integers $X\to\infty$ use the same arbitrary
sampling weights on primes $X<p\le2X$ for all windows
\[
  4X\le A\le6X,\qquad B=(4X)^{e^s}.
\]
Uniformly in $A$, these are eventually admissible, $B/A\to\infty$,
$\log B=o(X)$, and
\[
  v(A)=\ls(A,B)=s-\log\frac{\log A}{\log(4X)}\ \longrightarrow\ s .
\]
Let $P_X$ denote the common observed law, which is independent of $A$ by
\eqref{gap}. For all large $X$ the two extreme windows satisfy
\begin{equation}\label{void}
 \max_{A\in\{4X,6X\}}
   |P_X\{0\}-e^{-v(A)}|
 \ \ge\ \frac{e^{-s}\log(3/2)}{2\log(4X)} .
\end{equation}
For total variation put $k=\lceil s\rceil-1$, $\delta_X=\log(\log(6X)/\log(4X))$
and $F_k(v)=\prob(Z_v\le k)$. For all sufficiently large $X$,
\begin{align}
  \sup_{4X\le A\le6X}\TV(P_X,\Po(v(A)))
   &\ge \inf_P\sup_{4X\le A\le6X}\TV(P,\Po(v(A)))\notag\\
   &=\frac{F_k(s-\delta_X)-F_k(s)}{2}\notag\\
   &\sim\frac{\log(3/2)}{2\log X}\,e^{-s}\frac{s^k}{k!}.
   \label{minimax}
\end{align}
The infimum ranges over all probability laws on the nonnegative integers.

\pf Since $e^s>1$, $B/(6X)\to\infty$, and $\log B=O_s(\log X)$
puts $B$ below every square root in the sample eventually. The two predicted
zero probabilities are $\log(4X)/\log B$ and $\log(6X)/\log B$. Half of their
difference gives \eqref{void} by the triangle inequality.

Eventually $k<s-\delta_X\le s\le k+1$. For any two rates in this interval
the Poisson masses at $j\le k$ decrease as the rate increases, and those at
$j\ge k+1$ increase. This follows by differentiating $e^{-v}v^j/j!$.
Consequently the distance between two such laws equals the difference of
their $F_k$ values in absolute value. Half the distance between the extreme
laws is a lower bound for every $P$. Their equal mixture attains
this lower bound. Indeed, by convexity of total variation in its first
argument, the distance from the mixture to an intermediate law is at
most the average of the distances from the two extreme laws. The two
distances add up to the distance between the extremes, by the formula
for $F_k$. Finally
$F_k'(v)=-e^{-v}v^k/k!$ and $\delta_X\sim\log(3/2)/\log X$.\End

The constant is optimal given only that the observed laws coincide. This
rules out a uniform $o(1/\log X)$ error for the displayed rates. The lower
bound tends to zero, so it leaves ordinary convergence at positive mean open.

\section{No common rate of convergence}\label{sec:slow}
\hyperlink{thm6}{Theorem~6} compares polynomial windows whose means approach $s$ at slightly
different speeds. Here all the means are \emph{exactly} $s$ and even the
successive ratios of both endpoints tend to one.

\lead{\thmtitle{7}}Fix $s>0$. Let $\varepsilon_X>0$ tend to zero at any prescribed
speed and let $h_X$ be any integer sequence tending to infinity. There are common
endpoints $A_X,B_X$ on the primes $X<p\le2X$ satisfying \eqref{range} with
$\ls=s$ eventually and $\log B_X=o(X)$. Both endpoints increase strictly and
the successive increments of their logarithms decrease weakly to zero. There
are integers $k_X\to\infty$ with $k_X\le h_X$ eventually such that, for
\emph{every} choice of weights, the observed law $P_X$ and $Q=\Po(s)$ satisfy
\[
 P_X([k_X,\infty))=0,\qquad
 \frac{\TV(P_X,Q)}{\varepsilon_X}\ge
 \frac{Q\{k_X\}}{\varepsilon_X}\longrightarrow\infty .
\]
For each sequence of weights there is even a \emph{single fixed} event
$E\subseteq\mathbb N_0$ with
\[
          \limsup_X \frac{|P_X(E)-Q(E)|}{\varepsilon_X}=\infty.
\]

\pf Set $d=e^{-s}$ and $K_n=\lceil 2(n+1)/d\rceil+n$ for $n\ge0$.
Choose nondecreasing integers $u_X\to\infty$ so slowly that eventually, with
$n=u_X$,
\[
   4X<2^{dX/(n+1)},\qquad K_n\le h_X,\qquad
   n\varepsilon_X<Q\{K_n\}.
\]
For each fixed $n$ all three inequalities hold from some stage onward.
Choose strictly increasing starting stages and use $n$ until the next stage.
Take $u_X=0$ before the first stage. Define
\[
  F_X=\sum_{j=0}^{X-1}\frac{1}{u_j+1},\qquad
  B_X=2^{F_X},\qquad A_X=2^{dF_X},\qquad k_X=K_{u_X}.
\]
The increments of $F_X$ decrease weakly to zero, so $F_X=o(X)$ by Ces\`aro
averaging. Also $F_X\ge X/(u_X+1)$, whence $A_X>4X$ eventually and
$F_X\to\infty$. This gives the mean, the ratio and the strict upper cutoff.
Since $A_X^{k_X}\ge 2^{2X}>M_p$, the first conclusion follows from \eqref{prod}.

To obtain a fixed event, identify subsets of $\mathbb N_0$ with their binary
indicator sequences, a compact metric space in the product topology.
For a probability law $R$, the map $E\mapsto R(E)$ is continuous by
uniform approximation with finite sums. For each integer $m\ge1$ the set
\[
  \bigcup_{X\ge m}\{E:|P_X(E)-Q(E)|>m\varepsilon_X\}
\]
is open and dense. Indeed, prescribe finitely many bits. Choose $X\ge m$ so
large that $k_X$ lies beyond them and $Q\{k_X\}>2m\varepsilon_X$.
Toggling just this bit changes the signed error by $Q\{k_X\}$, so one of
the two choices belongs to the union. Baire's theorem gives an event in
all these sets, even simultaneously for any countable list of weight
sequences.\End

Since $k_X\to\infty$, the probability $Q\{k_X\}$ tends to zero. The
theorem rules out a common rate, but the lower bound is consistent
with convergence for each choice of endpoints.

\section{An exact threshold for the three classes}
For a Poisson approximation to the full count in \hyperlink{thm3}{Theorem~3} we needed
$\beta\to0$. Suppose we ask only for the probabilities of zero, one and
at least two points. For these three classes we can obtain exact agreement
even when $\beta$ is fixed.

\lead{\thmtitle{8}}Let $0<\ell<\beta$. There exists a random finite set
$S\subseteq[\ell,\beta]$ with $\sum_{x\in S}x\le1$ such that for every
$\ell\le a<b\le\beta$, writing $N=|S\cap[a,b]|$,
\begin{equation}\label{cells}
 \prob(N=0)=\frac ab,\qquad
 \prob(N\ge2)=1-\left(1+\log\frac ba\right)\frac ab
\end{equation}
if and only if $\beta\le1/3$. Thus a \emph{single} configuration law can
match the grouped probabilities on \emph{all} closed intervals at once up to
that cutoff. This is a result for the real points of Section~\ref{sec:real}.

\minor{Why a larger cutoff fails}
Suppose $\beta>1/3$. Put $c=\max(\ell,1/3)$, $z=\sqrt{c\beta}$,
$t=\log(\beta/z)$ and $r=e^{-t}$. A uniform upper bound $\eta$ on the
grouped total variation errors must satisfy
\begin{equation}\label{groupgap}
  \eta\ \ge\ \frac{(1-r)\{1-(1+t)r\}}{3}>0 .
\end{equation}
Indeed, for small $h>0$ the two disjoint intervals $[c+h,z]$ and
$[z+h,\beta]$ lie inside $[c+h,\beta]$. The latter contains at most two
points since $3(c+h)>1$. Hence the sum of the two shorter grouped counts
is bounded above by the larger grouped count. As in \hyperlink{thm2}{Theorem~2}, the mean
error is at most $2\eta$ per interval. Thus
\[
 f\left(\log\frac{z}{c+h}\right)
 + f\left(\log\frac{\beta}{z+h}\right)
 - f\left(\log\frac{\beta}{c+h}\right) \le 6\eta .
\]
Let $h\downarrow0$ in this deterministic inequality. The limit on the left
is $2f(t)-f(2t)=2(1-r)\{1-(1+t)r\}$. This proves \eqref{groupgap}
without assuming that the random set avoids the splitting point.

\newpage
\minor{Construction for $\beta\le1/3$}
For $z=(u,v)\in(0,1)^2$ define $Rz=(v,1-u)$ and $g(z)=-\log u$.
The rotation $R$ preserves area and $R^4$ is the identity. Give
\[
 \mathcal D=\{(z,w):z\in(0,1)^2,\ 0\le w<g(z)\}
\]
ordinary volume. This is a probability measure because
$\int_0^1-\log u\,du=1$. Choose $(z,w)$ with this law and put
\[
 T_0=w,\qquad T_{i+1}=T_i+g(R^{i+1}z),\qquad x_i=\beta e^{-T_i}.
\]
Keep the $x_i$ that are at least $\ell$. Each gap is positive and any
three consecutive gaps sum to at least one, since
$-\log u-\log(1-u)\ge1$. Thus the set is finite, with a bound on its size depending only on $\ell,\beta$.

\minor{The sum of the points}
The ratios $x_{i+1}/x_i$ cycle through $v,1-u,1-v,u$. Starting at any
phase they have the form $r,s,1-r,1-s$ repeated. The sum of the successive
products, including the empty product, is
\[
  \frac{1+r+rs+rs(1-r)}{1-rs(1-r)(1-s)}\le3.
\]
To see this, three times the denominator minus the numerator equals
\[
 (1-r)(2-r)+r(1-s)\{2-r-3s(1-r)\}.
\]
As the term in braces is at least $-(1-r)$, the expression is at
least $(1-r)(2-r-r(1-s))\ge0$.
Since $x_0\le\beta\le1/3$, even the untruncated sum is at most one.

\minor{Invariance under a change of origin}
In the time coordinate, a closed interval $[a,b]$ becomes $[t,t+L]$ for
$t=\log(\beta/b)\ge0$ and $L=\log(b/a)>0$. Truncation does not affect
the count there. Let $n$ be the least index with $T_n\ge t$. The state
$(R^nz,T_n-t)$ has the same law on $\mathcal D$ as $(z,w)$.
Indeed, on each piece with $n$ fixed we apply
$(z,w)\mapsto(Rz,w+g(Rz))$ $n$ times and subtract $t$ from the last coordinate. Each operation preserves volume on the whole square times
the real line. The images of the pieces selected by $n$ partition $\mathcal D$.
For a given $(z',w')\in\mathcal D$ start with $(y,v)=(z',w'+t)$ and
replace $(y,v)$ by $(R^{-1}y,v-g(y))$ while $v\ge g(y)$. The backward
gaps again diverge in sum, so we stop in $\mathcal D$. This gives the
unique preimage. Summing the volumes over the pieces proves invariance.

\minor{The three probabilities}
It now suffices to start at time zero. With $x_+=\max(x,0)$, integration
over $w$ gives
\[
   \prob(N=0)=\int_0^1(-\log u-L)_+\,du=e^{-L}.
\]
At least two points arrive by time $L$ precisely when $w-\log v\le L$. Thus
\begin{align*}
 \prob(N\ge2)
 &=\int_0^1\int_0^1\min\{-\log u,(L+\log v)_+\}\,du\,dv\\
 &=\int_{e^{-L}}^1(1-e^{-L}/v)\,dv=1-(1+L)e^{-L}.
\end{align*}
The second equality uses $\int_0^1\min(-\log u,y)\,du=1-e^{-y}$
for $y\ge0$. This gives \eqref{cells} and completes the proof.\End

The gaps repeat every four steps and are dependent. On any $[a,b]$ with
$a<b$ the full count is bounded by $\lfloor1/a\rfloor$, while a Poisson
variable of mean $\log(b/a)$ exceeds this bound with positive probability.

\newpage
\section{Choosing the interval from the factors}\label{sec:select}
In \hyperlink{thm1}{Theorem~1}(i) the same two endpoints work for a whole block. In part
(ii) we used powers of $M_p$ with fixed exponents. If we allow arbitrary
functions of $p$, we can also use its value to find the prime divisors of
$M_p$ and then choose the interval. This gives a counterexample even when
the endpoints are bounded by powers of $p$ and the mean is fixed.

\lead{\thmtitle{9}}Fix $s>0$ and $\gamma=e^s$. There are functions $A(p),B(p)$
such that for all large prime exponents
\[
        p^2\le A<B=A^\gamma\le (2p^{2\gamma})^\gamma,\qquad
        \ls(A,B)=s,\qquad \divs(A,B)\ne1 .
\]
Consequently $B/A\to\infty$, $\log B=o(p)$ and \eqref{range} holds.
The total variation error is at least $se^{-s}$ under \emph{every} choice
of weights on these exponents. This includes uniform sampling of every
prime in $(X,2X]$.

\pf Consider any finite set of points, a starting value $L>1$
and an ceiling $U>L^{\gamma^2}$. Among closed windows
$[A,A^\gamma]$ with $A\ge L$ and $A^\gamma\le U$, some window has a count
different from one. First try $[L,L^\gamma]$. If it contains exactly one
point $q$, try $[q,q^\gamma]$. If that also contains just one point, it is
$q$. Slide the lower endpoint slightly to the right of $q$ while retaining
the rule $B=A^\gamma$. There is room because $q^\gamma\le L^{\gamma^2}<U$.
Finiteness and continuity ensure that the right endpoint admits no new
point for a sufficiently small move. The resulting window is empty.

This ceiling condition is sharp for arbitrary finite point sets. When
$U\le L^{\gamma^2}$ every allowed window contains $L^\gamma$, so the set
$\{L^\gamma\}$ defeats the selection claim. Applied to the prime divisors
of $M_p$ with $L=p^2$ and $U=(2p^{2\gamma})^\gamma$, the rule gives the
displayed bounds and $B/A\ge p^{2(\gamma-1)}$. The missing singleton has
Poisson probability $se^{-s}$.\End

\minor{A concrete example}
For $s=\log 2$ first take $[p^2,p^4]$. Keep it if the count differs from
one. Otherwise let $q$ be the unique prime divisor in this interval and
try $[q,q^2]$. Again keep the interval if the count differs from one.
If both counts equal one, take
\[
             \big[\sqrt{q^2+1/2},\, q^2+1/2\big].
\]
The new interval contains no prime factor, and its upper endpoint is the
square of its lower endpoint. This makes the predicted probability of one
equal to $(\log 2)/2$, whereas the selected count never equals one.

The argument leaves open what happens if one always uses $[p^2,p^4]$.

\minor{A criterion for all choices of endpoints}
Let $U$ and the law of $p$ be as in Section~\ref{sec:real}, with \emph{all} functions
of $p$ and the stage allowed. Define
\[
   \Lambda=\log\frac{\log U}{\log(2p)},\qquad
   H=\{\text{some prime divisor of }M_p\text{ is at most } U\}.
\]
\lead{\thmtitle{10}}For the actual divisor counts the following are equivalent.
\begin{enumerate}
\setlength{\itemsep}{3pt}\setlength{\topsep}{3pt}
\item Every admissible rule has vanishing total variation error against its
mixture of predicted Poisson laws.
\item Every admissible rule has vanishing absolute error for the probability
of \emph{zero} divisors.
\item $\Lambda\to0$ in probability and $\prob(H)\to0$.
\end{enumerate}
In particular the universal assertion with this endpoint quantifier can
only hold when both laws concentrate at zero.

\pf Clearly (i) implies (ii). To prove (ii) $\Rightarrow$ (iii), fix $t>0$ and put $\gamma=e^{t/2}$. On $F=\{\Lambda\ge t\}$
we can use the adjacent intervals $I,J$ and their union $K$ given by
\[
    I=[2p,(2p)^\gamma],\qquad
    J=[(2p)^\gamma,(2p)^{\gamma^2}],\qquad K=I\cup J .
\]
Use one further rule $R$ which selects $I$ if $I$ is empty of prime
divisors and selects $J$ otherwise. This choice uses only one bit about
the factors. Off $F$ use $[3/2,2p]$ for all four rules. In either case
the endpoint ratios tend to infinity in probability.

The void events for $K$ and $R$ are respectively the intersection and
the union of the void events for $I,J$. Thus the signed sum of actual
void probabilities, with signs $+,+,-,-$, is exactly zero. The same
sum for the four predictions is
\[
                    \prob(F)(e^{-t/2}-e^{-t}).
\]
In particular at least one absolute error is at least a quarter of this
quantity. If all errors vanish, then $\prob(F)\to0$. This holds for
every $t>0$, proving the first condition in statement (iii).

For $[3/2,U]$ the actual nonzero probability is $\prob(H)$ and its
prediction is $\E(1-e^{-\Lambda})\to0$ by boundedness. Statement (ii) gives
$\prob(H)\to0$. Conversely, in any admissible interval the observed
nonzero probability is at most $\prob(H)$ and the predicted one is at
most $\E(1-e^{-\Lambda})$. Their sum bounds total variation by comparison
with the point mass at zero. This proves statement (i), uniformly over
the allowed choices.\End

\hyperlink{thm3}{Theorem~3} fixes one conditional law before any endpoint rule is chosen.
The rule cannot observe the realized configuration. In \hyperlink{thm10}{Theorem~10} the rule
can use the actual divisors determined by $p$.

\section{A growing family of disjoint intervals}\label{sec:joint}
Suppose instead that the intervals are fixed in advance and are common to
all the primes in $(X,2X]$. One can ask whether the counts in disjoint
intervals behave like independent Poisson variables. If we allow the
number of intervals to grow, there need not be enough prime exponents
to realize even a small part of the predicted distribution.

\lead{\thmtitle{11}}Put $X=2^{5n}$ and define
\[
 L_i=X^{2^{i+1}},\qquad I_i=(L_i,L_{i+1}],\qquad 0\le i<4n .
\]
Each window satisfies \eqref{range} for all sufficiently large $n$, with
$\ls=\log 2$ exactly. The largest upper endpoint has logarithm $o(X)$.

In each window record $0$, $1$ or $2$ according as the count is zero, one,
or at least two. Let $P_n$ be the law of this vector and $Q_n$ the joint law
obtained by grouping $4n$ independent $\Po(\log 2)$ counts in the same way.
For \emph{any} weights on the prime exponents in the block,
\[
           \TV(P_n,Q_n)\ \ge\ 1-\left(\frac{512}{625}\right)^{n/2}
                      \ \longrightarrow\ 1 .
\]
The same bound holds before grouping, since every event of the grouped
counts pulls back to an event of the exact counts.

\pf All endpoints are composite, so using closed windows gives
the same counts. For large $n$, $L_0=X^2>2p$, $L_{i+1}=L_i^2$ and
$L_{i+1}/L_i\ge X^2$. The remaining size conditions follow from
\[
      \frac{\log L_{4n}}X
       =\frac{2^{4n+1}\cdot 5n\log 2}{2^{5n}}
       =\frac{10 n\log 2}{2^n}\longrightarrow0 .
\]
The three proposed probabilities in one window are
\[
       w_0=\tfrac12,\qquad w_1=\tfrac12\log 2,\qquad
       w_2=\tfrac12(1-\log 2).
\]
The sum of their squares is less than $2/5$, using $0.69<\log 2<0.70$.

Let $S_n$ be the set of vectors realized by at least one exponent in the
block. There are at most $X$ integers available, so $|S_n|\le X$ and
$P_n(S_n)=1$. Under independence the probability of a vector $v$ is
$\prod_i w_{v_i}$. Cauchy--Schwarz gives
\[
 \begin{aligned}
 Q_n(S_n)^2
 &\le |S_n|\sum_{v\in\{0,1,2\}^{4n}} Q_n\{v\}^2
   = |S_n|\left(\sum_{j=0}^2 w_j^2\right)^{4n}\\
 &\le 2^{5n}(2/5)^{4n}=(512/625)^n.
 \end{aligned}
\]
Testing $S_n$ proves the assertion.\End

The argument uses only the number of possible exponents. It leaves open
the joint limit for any fixed number of the intervals.

\section{A question for a single interval}
Take the first interval of Section~\ref{sec:joint} and now let $X$ run through
all large integers. Since $X^2$ is composite, we may include the lower
endpoint. We have $\ls(X^2,X^4)=\log 2$. Is it true that
\[
  \frac{\#\{X<p\le 2X:p\text{ prime},\ \divs(X^2,X^4)=0\}}
       {\pi(2X)-\pi(X)}\longrightarrow\frac12\,?
\]
Here $\pi(x)$ is the number of primes up to $x$. The upper bound $\lfloor\log M_p/(2\log X)\rfloor$ tends to infinity uniformly, so the Poisson probability it excludes tends to zero. The
example of Section~\ref{sec:jump} has a mean tending to zero, and
Section~\ref{sec:slow} rules out a common rate without ruling out
convergence for any particular interval. The selection in Section~\ref{sec:select} depends on which
divisors occur. None of these arguments decides the question.

\lead{Formal proof}For the prime number theorem, including its form for
arithmetic progressions, we use the formalization of Balderas et al.\
\cite{pnt} in mathlib.

\lead{Use of AI tools}The research, the programs and a draft of this paper were developed
with the assistance of AI models. The main AI contributions to the proof came from
GPT-6.3 Astra. The author is responsible for the content.

\begingroup
\small
\pdfbookmark[1]{References}{biblio}

\endgroup
\end{document}